\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\allowdisplaybreaks[2]
\title[Quantization of calibrated scores]{Sharp quantization laws for calibrated scores under all binary decisions}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Sharp quantization laws for calibrated scores under all binary decisions},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
A calibrated binary probability must be compressed before the decision costs are known. For $k$ messages the greatest possible optimal threshold regret is $1/(4k^2)$. A two-price quantile scan solves the minimax problem over all bounded decision menus. We obtain the limiting constants for every probability law, including arbitrary mixtures of densities, atoms and singular continuous parts. Only the absolutely continuous part enters the leading constant. For regular fractal supports of dimension $s$ both losses have order $k^{-1-1/s}$.
\end{abstract}
\maketitle

\section{The two criteria}

Let $Y$ be binary and $X\in[0,1]$ satisfy $\E[Y\mid X]=X$.
A release $Z$ is a random function of $X$, conditionally independent
of $Y$, taking at most $k$ values. Relabel it by $M=\E[X\mid Z]$.
Then $M$ is calibrated and sufficient for deciding about $Y$ given $Z$.
For $0\le t\le1$ write
\[
 D(t)=\E(X-t)_+-\E(M-t)_+.
\]
This is the lost value in classification with reward $1-t$ for a
correct positive decision and $t$ for a correct negative decision,
zero otherwise. Let $H_k$ be the infimum of $\sup_t D(t)$ over
releases. Let $B_k$ be the infimum of the largest value lost over
\emph{all} finite menus of actions with payoffs in $[0,1]$ in each
state. Both criteria use the source law of $X$ as given.

\begin{theorem}\label{sharp}
For every $k\ge1$,
\[
 \max_{\mathcal L(X)} H_k=\frac{1}{4k^2},\qquad
 H_k\le B_k\le 2H_k .
\]
For the uniform distribution, $H_k=1/(8k^2)$ and
$B_k=1/(4k^2)$. An extremizer for the first maximum is the distribution
on the $k+1$ grid points $j/k$ with masses $1/k$ except for half these
masses at the two endpoints.
\end{theorem}

Blackwell's comparison theorem \cite{B} orders signals by their value
for every decision problem. Kurkoski and Yagi \cite{K} optimize a
binary channel quantizer for mutual information. Perez-Lebel et al.\
\cite{P} study decision regret and grouping loss. Here one designs a
single calibrated release to protect against the worst future task.
The cardinality budget is on messages, with independent tie splitting
permitted when a source atom straddles a boundary.

\section{All tasks from two prices}

\begin{lemma}\label{prices}
For a fixed release the largest loss over bounded decision problems is
\begin{equation}\label{price}
 \min\{a+b:a,b\ge0,\quad D(t)\le a(1-t)+bt
                   \text{ for every }0\le t\le1\}.
\end{equation}
Some menu of at most three actions attains this value.
\end{lemma}

\begin{proof}
A menu has value function $F(x)=\max_i((1-x)u_i+xv_i)$ with
$0\le u_i,v_i\le1$. Each successive active line drops the left
endpoint by $t\lambda$ and raises the right endpoint by $(1-t)\lambda$
at a slope jump $\lambda$ at $t$. Consequently
$\sum t\lambda\le1$, $\sum(1-t)\lambda\le1$. Conversely any
finite list of nonnegative jumps satisfying these two conditions
is attained by starting with endpoints $(1,0)$ and successively
performing these changes in increasing order of $t$. Adjacent lines
cross at their designated points and the slopes are increasing.
The loss $\E F(X)-\E F(M)$ is $\sum\lambda D(t)$.

Between successive atoms of $M$, including boundary intervals,
$D$ is convex. Splitting a jump between bracketing endpoints while
preserving its mass and first moment cannot decrease the objective.
The resulting finite linear program has two resource constraints,
so it has an optimum with at most two positive jumps. Its dual
is \eqref{price}, since the same convexity extends all constraints
from endpoints to the intervals.
\end{proof}

Let $Q$ be the increasing quantile of $X$ on $(0,1)$. For an
interval $I$ of quantile mass $p>0$ define
\[
 m_I=p^{-1}\int_I Q,\qquad G_I=\int_I (Q-m_I)_+ .
\]
Empty intervals may be dropped.

\begin{theorem}\label{greedy}
For any $a,b\ge0$ the following procedure decides whether
$D(t)\le a(1-t)+bt$ can be achieved with $k$ messages.
Starting at zero, take the longest remaining initial interval $I$
such that
\begin{equation}\label{allow}
 G_I\le a(1-m_I)+bm_I .
\end{equation}
Repeat at the new endpoint. Feasibility is equivalent to reaching
one in at most $k$ steps. Release each bin mean. Thus $B_k$ is the
minimum $a+b$ for which the scan succeeds, and $H_k$ is the minimum
common price $a=b$ for success.
\end{theorem}

\begin{proof}
Given any release, order its atoms by increasing mean. Use their
masses in this order to cut consecutive quantile bins. The new
release dominates the old for every call value $\E(M-t)_+$.
Indeed the old value uses a suffix of messages, of total mass $p$,
and equals the integral of $X-t$ on that event. Its value is at
most the integral over the upper $p$ quantile mass, which is at
most the new call value. The first inequality follows by subtracting
the boundary quantile and keeping only the positive differences
above it. Thus it suffices to consider consecutive bins.

The call gap contributed by one bin is
\[
 D_I(t)=\min\left(\int_I(Q-t)_+,\int_I(t-Q)_+\right).
\]
It vanishes outside the bin's value range and is largest at $m_I$.
The ranges have disjoint interiors. The function $D_I$ is convex
on each side of $m_I$, so \eqref{allow} is equivalent to the full
affine majorization there. From the minimum formula a subinterval
of an admissible bin is admissible. Continuity of the integrals
uniformly in $t$ gives closedness, allowing the empty interval.
Induction now shows that the greedy right endpoint after any number
of steps dominates that of every feasible partition. The optimal
prices exist by compactness of ordered cuts and bounded price pairs,
using uniform continuity of the call integrals.
\end{proof}

For finite rational inputs a scan uses only rational arithmetic. On the last atom being
considered, the running mean is a ratio of affine functions of the
included mass. Between crossings of support points $G_I$ is affine
in that mean, using the integral of $(m_I-Q)_+$ over the fixed lower
atoms. Hence every stopping point for rational prices is rational.
On a price grid of mesh $1/L$ in $[0,1]^2$, round both optimal prices
up. The resulting minimum is within $2/L$ of $B_k$. Feasibility is
increasing in each price, so advancing the first price and reducing
the second searches this frontier in $O(L)$ scans.

\section{Sharp finite constants}

\begin{proof}[Proof of Theorem~\ref{sharp}]
The two-price formula gives $H_k\le B_k\le2H_k$. For a bin of mass
$p$ and essential width $w$ the chord bound on $(x-m_I)_+$ between
its endpoints gives $G_I\le pw/4$. Run the constant-price scan at
$\delta=1/(4k^2)$. If $k$ bins leave positive mass then every
stopping bin has $G_I=\delta$ by continuity. Yet
\[
 2k\sqrt\delta\le\sum_I\sqrt{p_Iw_I}
 \le\sqrt{\sum_I p_I\sum_I w_I}<1 ,
\]
a contradiction.

For the grid distribution let $C(t)=\E(X-t)_+$. The call function
of any $k$-message release is a convex polygon below $C$, with
two exterior lines $1/2-t,0$ and at most $k-1$ other lines. Consider
the $k$ midpoints $(j-1/2)/k$. Each exterior line misses $C$
there by at least $1/(4k^2)$, using the corresponding endpoint
atom. One interior supporting line cannot miss by strictly less
than $1/(4k^2)$ at two consecutive midpoints. In fact the average
of the two values of $C$ exceeds its value at their common grid
point by precisely $1/(4k^2)$, from the slope jump $1/k$. The line
would cross above $C$ at that point. By convexity of $C$ minus the
line, nonconsecutive pairs are excluded as well. Counting proves
the lower bound.

For uniform $X$, a bin of length $p$ has $G_I=p^2/8$. Equal bins
optimize the constant price. In the two-price problem multiply
\eqref{allow} by $p$ and sum. As $\sum p m_I=1/2$,
\[
 (a+b)/2\ge \sum_I p_I^3/8\ge 1/(8k^2).
\]
Equal bins and equal prices give equality.
\end{proof}

\section{The limiting cost of each criterion}

\begin{theorem}\label{density}
If $X$ has a continuous strictly positive density $f$ on $[0,1]$, then
\begin{align*}
 \lim_{k\to\infty} k^2 H_k
 &=\frac18\left(\int_0^1\sqrt{f(x)}\,dx\right)^2,\\
 \lim_{k\to\infty} k^2 B_k
 &=\frac18\min_{0\le s\le1}
 \left(\int_0^1\sqrt{\frac{f(x)}{s(1-x)+(1-s)x}}\,dx\right)^2 .
\end{align*}
\end{theorem}
\begin{proof}
For a bin in value space of width $h$, the mean differs from its
midpoint by $o(h)$ uniformly as $h\to0$, by uniform continuity and
the positive minimum of $f$. Thus $G_I=(1+o(1))f(x)h^2/8$ uniformly
for any point $x$ in the bin. For a positive continuous affine
weight $w$, cut equal masses of $\sqrt{f/w}$. The mesh tends to
zero and the largest ratio $G_I/w(m_I)$ is at most
$(1+o(1))(\int\sqrt{f/w})^2/(8k^2)$. Use $w=1$ or
$w=s(1-x)+(1-s)x$. The latter integrals depend continuously on
$s\in[0,1]$ by domination with a constant times
$\min(x,1-x)^{-1/2}$.

For the reverse bounds an optimal partition has mesh $O(1/k)$ by
Theorem~\ref{sharp} and $G_I\ge(\min f) h^2/8$, using the longer
side about the mean in the equal positive and negative integrals.
In the second problem pass to a subsequence where $a/(a+b)$
converges to $s$. On any compact subinterval of $(0,1)$ the
normalized affine prices converge uniformly to a positive weight
$w$. Each bin meeting that subinterval contributes at most
$(1+o(1))\sqrt{8 B_k}$ to the integral of $\sqrt{f/w}$ over the
subinterval. Sum and exhaust $(0,1)$. The same argument with $w=1$
gives the constant-price conclusion.
\end{proof}

\section{Arbitrary source laws}

For smooth sources the local bin cost comes from the midpoint of a short interval. A singular measure can be dense in that interval, so no uniform pointwise density expansion is available. We instead budget a separate set of extra cuts for the singular part. The result is a counterpart for decision regret of the distinction between densities and singular laws in classical quantization \cite{GL}.

\begin{theorem}\label{alllaws}
Write the law as $f(x)\,dx+\nu$, with $\nu$ singular. Both formulas of Theorem~\ref{density} hold for this $f$ without any positivity or regularity requirement. In the minimum use extended integrals and ignore endpoint values on Lebesgue null sets.
\end{theorem}
\begin{proof}
First fix a strictly positive affine function $w$ and let $R_k(w)$ denote the optimal maximum of $D(t)/w(t)$. For a positive continuous density $g$, not necessarily normalized, put $J_g=\int\sqrt{g/w}$. Write $L_g(\delta)$ for the number of bins sufficient for weighted error at most $\delta$. The equal-integral construction in Theorem~\ref{density} permits
\[
 \limsup_{\delta\downarrow0}\sqrt{\delta}\,L_g(\delta)\le J_g/\sqrt8.
\]
This follows by rounding $(1+\epsilon)J_g/\sqrt{8\delta}$ up and sending $\epsilon$ down to zero.

Take such a $g$ with $\|f-g\|_1\le\eta$, and fix $0<\theta<1$. Use its value cuts at tolerance $(1-\theta)\delta$. It suffices to refine until every resulting bin of width $h$ has
\[
 h\,\zeta(I)\le\theta\delta\min w,\qquad
 \zeta=(f-g)_+\,dx+\nu .
\]
Indeed at any threshold inside the bin, each of the two integrals in the minimum formula for $D_I$ increases by at most $h\zeta(I)$ over the corresponding integral for $g$. Refining a bin can only decrease those integrals. To handle atoms, use the ordered quantile parameter for the combined measure $g\,dx+\zeta$. Every cut then specifies how to split an atom. The source law is dominated by the combined measure, and its induced ordered bins implement that same splitting.

Choose a finite union of intervals of total length at most $\eta$ carrying all but $\eta$ of $\nu$, by regularity and singularity. Include its boundaries as cuts. On each of the finitely many component intervals of this union and its complement, independently construct cuts for $\zeta$ at product tolerance $b=\theta\delta\min w$. On an interval of length $l$ and mass $p$, at most $1+\sqrt{lp/b}$ bins suffice. Use the continuous coordinate
\[
 \tfrac12\big((x-x_{\rm left})/l+
               \text{accumulated mass}/p\big)
\]
along the interval, traversing atoms by linear interpolation. Cut this coordinate at spacing $\sqrt{b/(lp)}$. The arithmetic-geometric mean inequality gives the product condition. Zero mass or length needs no subdivision. Overlay these cuts with those for $g$. Cauchy--Schwarz bounds the sum of the $\sqrt{lp}$ by $\sqrt{\eta(1+\eta)}+\sqrt{2\eta}$. Consequently the limsup of $\sqrt\delta$ times the required count is at most
\[
 \frac{J_g}{\sqrt{8(1-\theta)}}+
 \frac{\sqrt{\eta(1+\eta)}+\sqrt{2\eta}}{\sqrt{\theta\min w}} .
\]
The first term converges with $\eta\to0$ by Cauchy--Schwarz and $|\sqrt f-\sqrt g|\le\sqrt{|f-g|}$. Then let $\theta\to0$. Taking $\delta=(J_f/\sqrt8+\epsilon)^2/k^2$ proves the upper bound. For $B_k$ optimize over positive affine weights $w_s=s(1-x)+(1-s)x$. An endpoint weight with finite integral can be approximated from inside since nearby weights dominate half of it.

For the lower bound take optimal ordered bins with $D(t)\le\delta_k w_k(t)$, where $\delta_k=H_k$ and $w_k=1$, or $\delta_k=B_k$ and the normalized weights come from Lemma~\ref{prices}. If the price vanishes take $w_k=1/2$. Pass to a subsequence with limiting weight $w$, and restrict to a compact interval $J$ inside $(0,1)$, where all weights exceed some $c>0$. Refine by its endpoints and a fixed mesh of width $h$. In each subinterval $I$ of length $l$ with midpoint $t$, both one-sided integrals under the original law are at least
\[
 (\inf_I g)l^2/8-l\int_I|f-g|.
\]
Here one may include gaps of zero mass in neighboring intervals, by extending the original quantile bins up to common boundary points. Contributions from boundary atoms are nonnegative. Since the minimum is at most $\delta_k w_k(t)$, summing square roots yields
\[
 \sum_{I\subset J} l\sqrt{\inf_I g/w_k(t)}
 \le (k+O_h(1))\sqrt{8\delta_k}+\sqrt{8\eta/c}.
\]
Pass first to a subsequence realizing the lower limit, then let $h\to0$, $\eta\to0$, and exhaust $(0,1)$ by $J$. This proves the two lower bounds. The minimum over $s$ exists by lower semicontinuity.
\end{proof}

\begin{theorem}\label{regular}
If for all support points $x$ and $0<r\le1$ one has
$c r^s\le\Prob(|X-x|\le r)\le C r^s$ with $0<s\le1$, then
$H_k\asymp B_k\asymp k^{-1-1/s}$ with constants depending only on $c,C,s$.
\end{theorem}
\begin{proof}
Some message has mass $p\ge1/k$. A ball about its mean of radius $r=(p/(2C))^{1/s}/2$ contains at most $p/2$ source mass by recentering at any support point inside it and doubling the radius. At the mean, the message contributes half its integrated absolute deviation, at least $pr/4$.

Conversely a maximal $r$-separated subset of the support has at most $3^s/(cr^s)$ points by disjoint balls of radius $r/3$. For large $k$ choose $r=3(ck)^{-1/s}$. Voronoi bins have width at most $2r$ and mass at most $Cr^s$. The chord bound and disjoint bin interiors finish the proof, enlarging the constants for bounded $k$.
\end{proof}

\section*{Quantizing experiments with more than two states}

Let $X$ be a posterior on the $d$-dimensional probability simplex
$\Delta_d$ with law $\mu$.  For a finite nonempty menu
$A\subset[0,1]^{d+1}$ put $F_A(x)=\max_{a\in A}a^t x$ and define
\[
 B_{k,d}(\mu)=\inf_{Z}\sup_A
 \E\big[F_A(X)-F_A(\E[X\mid Z])\big],
\]
where $Z$ ranges over randomized releases of $X$ with at most $k$
messages. In extending Theorem~\ref{alllaws}, the difficulty is that
a crease of $F_A$ can carry singular mass. Compare \cite{GL}.

\begin{slateconjecture}
For each $d\ge2$ there is a finite functional $L_d\ge0$ of the
density alone, vanishing only for zero mass, such that
\[
 \lim_{k\to\infty} k^{2/d}B_{k,d}(f\,dx+\nu)=L_d(f)
\]
for every probability law on $\Delta_d$, where $dx$ is relative
$d$-dimensional volume and $\nu\perp dx$.
\end{slateconjecture}

\begin{slatequestion}
For uniform $\mu$ on the triangle $\Delta_2$, let $B^{\rm pub}_{k,2}$
allow a public seed $S$ independent of $X$. Fix the seed law and
encoder family before the menu is chosen. Then draw the seed, reveal
it to both parties and average the loss over it for that menu.
Use at most $k$ messages per seed
and the posterior $\E[X\mid Z,S]$.  What is the limiting ratio
$B^{\rm pub}_{k,2}(\mu)/B_{k,2}(\mu)$?  Can mixing partitions strictly
lower the leading loss?
\end{slatequestion}

\begin{slatequestion}
At a fixed rate $R>0$ per simplex dimension, what is the limit
\[
 \lim_{d\to\infty}\ \sup_{\mu}
 B_{\lceil\exp(Rd)\rceil,d}(\mu)?
\]
Which sequences of posterior laws are least favourable when both
the dimension and the message budget grow?
\end{slatequestion}

\end{document}